\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!55!black,
  citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\setlist[itemize]{leftmargin=1.45em,itemsep=0.2em,topsep=0.35em}
\setlist[enumerate]{leftmargin=1.7em,itemsep=0.2em,topsep=0.35em}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\HH}{\operatorname{HH}}

\newcommand{\ch}{\operatorname{ch}}
\newcommand{\td}{\operatorname{td}}
\newcommand{\sig}{\operatorname{sig}}

\newcommand{\Q}{\mathbf Q}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}

\newcommand{\cO}{\mathcal O}

\newcommand{\contributorheading}{%
  \section*{Contributors, affiliations, and support}}

\title{\vspace{-1.5em}Derived invariance of the signature\\
and hodge numbers of fourfolds}
\author{Contributors: Benjamin Antieau, Andrei C\u{a}ld\u{a}raru, Ruoxi Li, Akhil Mathew,\\ Joshua
Mundinger, Noah Olander, and Martin Olsson}
\date{\today}
\hypersetup{pdftitle={Derived invariance of the signature and Hodge numbers of fourfolds}}

\begin{document}
\maketitle

\begin{abstract}
    \noindent We prove that a Fourier--Mukai equivalence between smooth proper complex
varieties of common even dimension preserves the topological signature.  The
proof extracts the signature from the symmetrization of the Mukai pairing on
even cohomology.  Combining this observation with known derived invariants and
the Hochschild--Kostant--Rosenberg decomposition shows that derived-equivalent
smooth projective fourfolds over any field of characteristic zero have the
same Hodge numbers. This argument and text was produced by ChatGPT 5.6 Sol.
\end{abstract}

\section{Introduction}

Let $X$ and $Y$ be smooth projective varieties.  Orlov conjectured that an
equivalence of bounded derived categories should induce an isomorphism of
rational Chow motives \cite{Orlov2005}.  Over a field of characteristic zero
one consequently expects all Hodge numbers to be derived invariants.  The
claim is false in positive characteristic \cite{AddingtonBragg2023}.

The main observation here is that the topological signature is already
encoded by the Euler pairing.

\begin{theorem}\label{thm:signature}
Let $X$ and $Y$ be smooth proper complex varieties of the same even dimension.
If a Fourier--Mukai kernel induces an equivalence
\[
  \Perf(X)\simeq\Perf(Y),
\]
then their topological signatures agree:
\[
  \sigma(X)=\sigma(Y).
\]
\end{theorem}

Projectivity is not used in Theorem~\ref{thm:signature}; properness supplies
compact oriented manifolds and proper cohomological pushforwards.  The
fourfold consequence is the following.

\begin{theorem}\label{thm:fourfold}
Let $k$ be a field of characteristic zero and let $X$ and $Y$ be smooth
projective fourfolds over $k$.  If there is a $k$-linear Fourier--Mukai
equivalence $\Perf(X)\simeq\Perf(Y)$, then
\[
 h^{p,q}(X)=h^{p,q}(Y)\qquad(0\leq p,q\leq4).
\]
\end{theorem}

\section{The cohomological Mukai pairing}

Let $X$ have complex dimension $n$.  For
$\alpha=\sum_{j=0}^n\alpha_{2j}\in H^{\mathrm{ev}}(X;\Q)$, put
\[
  \alpha^\vee=\sum_{j=0}^n(-1)^j\alpha_{2j}.
\]
For $A\in\Perf(X)$ its Mukai vector is
$v_X(A)=\ch(A)\sqrt{\td(X)}$, and the cohomological Mukai pairing is
\[
  P_X(\alpha,\beta)=\int_X e^{c_1(X)/2}\alpha^\vee\beta.
  \tag{2.1}\label{eq:mukai}
\]
This is the cohomological realization of the generalized Mukai pairing under
the modified HKR isomorphism; the relevant reference is C\u{a}ld\u{a}raru
\cite{Caldararu2005}, not the later abstract categorical treatment.
Riemann--Roch identifies it with the Euler pairing:
\[
  P_X(v_X(A),v_X(B))
  =\sum_i(-1)^i\dim_\C\operatorname{Ext}^i_X(A,B).
\]

For a kernel $E\in\Perf(X\times Y)$ define
\[
 T_E(\alpha)=p_{Y*}\!\left(
 p_X^*\alpha\,\ch(E)\sqrt{p_X^*\td(X)p_Y^*\td(Y)}\right).
\]
Grothendieck--Riemann--Roch shows that these transforms compose according to
convolution and that the transform for the right-adjoint kernel is adjoint
with respect to \eqref{eq:mukai}; see also \cite{Huybrechts2006}.  The
nonprojective Riemann--Roch input needed for smooth proper varieties is
available in \cite{NavarroNavarro2021}.  Hence:

\begin{proposition}\label{prop:isometry}
If $E$ induces a Fourier--Mukai equivalence between smooth proper complex
varieties of the same dimension, then $T_E$ is an isometry for the
cohomological Mukai pairings.
\end{proposition}

\section{Recovering the signature}

\begin{lemma}\label{lem:signature}
Let $X$ be smooth proper of complex dimension $2d$.  On
$H^{\mathrm{ev}}(X;\R)$ set
\[
 S_X(\alpha,\beta)=P_X(\alpha,\beta)+P_X(\beta,\alpha).
\]
Then $S_X$ is nondegenerate and
\[
  \sig(S_X)=(-1)^d\sigma(X).
\]
\end{lemma}

\begin{proof}
Introduce the symmetric form
\[
 Q_X(\alpha,\beta)=\int_X\alpha^\vee\beta.
\]
Since $(-)^\vee$ is the identity on the top-degree cohomology of a
$2d$-fold, graded commutativity gives
\[
 S_X(\alpha,\beta)
 =2\int_X\cosh\!\left(\frac{c_1(X)}2\right)\alpha^\vee\beta.
 \tag{3.1}
\]
The class $\cosh(c_1(X)/2)$ has a unique square root $B_X$ with constant term
one.  Its components have degrees divisible by four, so $B_X^\vee=B_X$.
Thus
\[
 S_X(\alpha,\beta)=2Q_X(B_X\alpha,B_X\beta).
\]
Multiplication by $B_X$ is a real automorphism, and the positive scalar two
does not change signature.

For $j<d$, Poincar\'{e} duality makes the restriction of $Q_X$ to
$H^{2j}(X;\R)\oplus H^{4d-2j}(X;\R)$ hyperbolic.  These summands contribute
zero signature.  On $H^{2d}(X;\R)$ the involution contributes $(-1)^d$,
so $Q_X$ restricts to $(-1)^d$ times the middle intersection form.  The
displayed formula follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:signature}]
Proposition~\ref{prop:isometry} identifies $S_X$ and $S_Y$.  Their signatures
agree, and Lemma~\ref{lem:signature} recovers the two topological signatures
with the same dimension-dependent sign.
\end{proof}

\section{The fourfold Hodge diamond}

We first work over $\C$.  Hodge symmetry and Serre duality give
\[
 h^{p,q}=h^{q,p}=h^{4-p,4-q}.
\]
Abuaf's theorem implies derived invariance of $H^*(X,\cO_X)$ in dimension at
most four \cite{Abuaf2017}; hence all boundary Hodge numbers agree.

Derived invariance of Hochschild homology and HKR give, for every $i$,
\[
 \dim_\C\HH_i(X)=\sum_j h^{i+j,j}(X).
 \tag{4.1}\label{eq:hkr}
\]
For $i\neq0$, the diagonal sums, the boundary values, and the two symmetries
determine all off-diagonal entries.  On the main diagonal only
$h^{1,1},h^{2,2}$ and $h^{3,3}=h^{1,1}$ remain.  The case $i=0$ of
\eqref{eq:hkr} shows that
\[
 2h^{1,1}(X)+h^{2,2}(X)
 =2h^{1,1}(Y)+h^{2,2}(Y).
 \tag{4.2}
\]

The Hodge-theoretic signature formula \cite{Voisin2002} is
\[
 \sigma(X)=\sum_{p,q}(-1)^q h^{p,q}(X).
 \tag{4.3}
\]
After the already known entries cancel, Theorem~\ref{thm:signature} gives
the independent equation
\[
 h^{2,2}(X)-2h^{1,1}(X)
 =h^{2,2}(Y)-2h^{1,1}(Y).
 \tag{4.4}
\]
Equations (4.2) and (4.4) determine both remaining numbers.  This proves
Theorem~\ref{thm:fourfold} over $\C$.

For an arbitrary characteristic-zero field, the varieties, mutually inverse
kernels, and convolution isomorphisms descend to a finitely generated
subfield $k_0\subset k$.  Choose an embedding $k_0\hookrightarrow\C$.
The complex result applies after base change, while coherent cohomology
commutes with field extension.  The dimensions over $k$, $k_0$, and $\C$
therefore agree, proving the general case.

\contributorheading

The original proof was produced by GPT-5.6 Sol (OpenAI) and checked by
Benjamin Antieau, Andrei C\u{a}ld\u{a}raru, Ruoxi Li, Akhil Mathew, Joshua Mundinger, Noah Olander,
and Martin Olsson.

\bibliographystyle{plainnat}
\bibliography{mathlake}
\end{document}